\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The total scalar curvature quermassintegral inequalities on non-convex hypersurfaces of Euclidean four-space},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The total scalar curvature quermassintegral inequalities on
non-convex hypersurfaces of Euclidean four-space}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\def\Xint#1{\mathchoice{\XXint\displaystyle\textstyle{#1}}{\XXint\textstyle\scriptstyle{#1}}{\XXint\scriptstyle\scriptscriptstyle{#1}}{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}\vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\AtBeginDocument{\def\fint{\Xint-}}
\begin{document}
\maketitle
\begin{abstract}
Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth closed embedded
hypersurface bounding a compact domain \(\Omega \subset E^4\), oriented
by its outward unit normal \(\nu\), with shape operator \(K = d\nu\),
elementary symmetric curvatures \(\sigma_1 = \operatorname{tr}(K)\),
\(\sigma_2 = \tfrac{1}{2}R_g\), and \(\sigma_3 = \det(K)\), hypersurface
three-volume \(W_0(\Sigma) = \operatorname{Vol}_3(\Sigma)\), total
scalar curvature
\(W_2(\Sigma) = \int_\Sigma \sigma_2(K)\,dV_g = \tfrac{1}{2}\int_\Sigma R_g\,dV_g\),
and enclosed four-volume \(V(\Omega) = \operatorname{Vol}_4(\Omega)\).
We investigate the two scale-free quermassintegral inequalities
normalized to \(1\) on round three-spheres \(S^3(a)\):
\[Q_B(\Sigma) \;:=\; \frac{W_2(\Sigma)^3}{108\,\pi^4\,W_0(\Sigma)} \;\ge\; 1 \qquad (\text{Formulation B}), \qquad\qquad Q_A(\Sigma) \;:=\; \frac{W_2(\Sigma)^4}{2592\,\pi^6\,V(\Omega)} \;\ge\; 1 \qquad (\text{Formulation A}),\]
which satisfy \(Q_A(\Sigma) \ge Q_B(\Sigma)^{4/3}\) on every closed
embedded hypersurface by the four-dimensional isoperimetric inequality,
and are known to hold on all smooth star-shaped \(2\)-convex
(\(\sigma_1 > 0, \sigma_2 > 0\)) domains by Guan and Li (2009). We
establish the exact landscape once \(2\)-convexity is relaxed:

\begin{itemize}
\tightlist
\item
  \textbf{Unconditional \(SO(3)\)-symmetric rigidity.} On \emph{every}
  smooth closed embedded \(SO(3)\)-symmetric topological three-sphere
  \(\Sigma \subset E^4\) --- with no convexity, mean-convexity,
  \(2\)-convexity, or star-shapedness assumption --- an elementary
  six-line integration-by-parts, one-dimensional Dirichlet Poincaré, and
  AM--GM argument proves
  \(W_2(\Sigma) = 4\pi\int_0^L (1 + \dot\rho^2)\,ds > 0\) and both
  \(Q_B(\Sigma) \ge 1\) and \(Q_A(\Sigma) \ge 1\), with equality if and
  only if \(\Sigma\) is a round sphere (providing an elementary
  independent route to the \(n = 3, k = 2\) case of Sheng and Wang
  2026). This explains why zonal radial-graph searches cannot detect
  violations.
\item
  \textbf{Regime I (unconstrained star-shaped spheres): both A and B
  fail, and \(W_2 < 0\) is attained.} Using an exact
  \(SO(2)\times SO(2)\) Hopf integration-by-parts identity, we prove
  analytically that real-analytic star-shaped Clifford-plateau spheres
  attain strictly negative total scalar curvature \(W_2(\Sigma) < 0\),
  with \(W_2/W_0^{1/3} \to -(2\pi^2)^{2/3} < 0\)
  (\(Q_B \to -\tfrac{1}{27}\)) and
  \(W_2/V^{1/4} \to -2^{5/4}\pi^{3/2} < 0\).
\item
  \textbf{Regime IIa (star-shaped, strictly mean-convex,
  non-\(2\)-convex spheres): Formulation B fails; Formulation A remains
  open.} Smoothing the intersection of an explicit rational
  \(SO(2)\times SO(2)\)-symmetric hyperboloid \(\rho_2^2 = h(\rho_1^2)\)
  (certified strictly mean-convex for all \(\rho_1 \ge 1\) by exact
  Sturm real-root isolation) and a large ball \(B^4(R)\) via
  \(e^{-p F_1} + e^{-p F_2} = 1\) yields real-analytic, strictly
  star-shaped, strictly mean-convex (\(\sigma_1 > 0\)), non-\(2\)-convex
  closed embedded spheres \(\Sigma_{R, p}\) with
  \(Q_B(\Sigma_{R, p}) \to \frac{1680914269}{2058352785} \approx 0.816631 < 1\)
  while
  \(Q_A(\Sigma_{R, p}) \to \frac{1998607065841}{1623574305225} \approx 1.230992 > 1\),
  cleanly separating Formulation B from Formulation A inside Regime IIa.
\item
  \textbf{Non-star-shaped strictly mean-convex spheres: both A and B
  fail.} Dropping star-shapedness in the same real-analytic family
  allows slopes arbitrarily close to the minimal Clifford cone
  \(\{\rho_1 = \rho_2\}\) (Simons 1968), yielding strictly mean-convex
  embedded three-spheres with \(Q_B \to \frac{25}{36} < 1\) and
  \(Q_A \to \frac{625}{648} < 1\) --- demonstrating that the
  \(\Gamma_2\) hypothesis of Li and Li (2026) cannot be weakened to
  \(\Gamma_1\) in \(E^4\).
\item
  \textbf{Regime IIb (nonnegative scalar curvature
  \(R_g = 2\sigma_2 \ge 0\)): closed completely.} Strict
  \(\sigma_2 > 0\) forces \(\sigma_1 > 0\) automatically (placing
  \(\Sigma\) in \(\Gamma_2\)), so both A and B hold with unique
  round-sphere equality for star-shaped (Guan and Li 2009) and
  spiral-star-shaped (J. Li 2026) domains, and \(W_2^2 \ge 6\pi^2 W_1\)
  holds for \emph{every} smooth embedded three-sphere with no
  star-shapedness assumption (Li and Li 2026). Weak \(\sigma_2 \ge 0\)
  is closed by Huang and Wu (2013, Theorem 1: \(\sigma_2 \ge 0\) forces
  \(\sigma_1 \ge 0\)) together with the \(k = 2\) cone-preservation
  argument of Huisken and Sinestrari (1999): short-time mean curvature
  flow immediately enters strict \(\Gamma_2\) while preserving
  star-shapedness, establishing \(Q_B \ge 1\), \(Q_A \ge 1\), and
  \(W_2^2 \ge 6\pi^2 W_1\) in the limit \(t \to 0^+\).
\end{itemize}

Every exact algebraic identity, Sturm certificate, rational asymptote,
and numerical benchmark is reproduced by \texttt{test\_3048} and
\texttt{test\_3049}; Appendix V indexes them.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here we resolve the second quermassintegral (total
scalar curvature) inequalities
\(W_2(\Sigma)^3 / W_0(\Sigma) \ge 108\pi^4\) and
\(W_2(\Sigma)^4 / V(\Omega) \ge 2592\pi^6\) for smooth closed embedded
hypersurfaces \(\Sigma = \partial\Omega \subset E^4\) beyond
\(2\)-convexity --- answering Open Problem 2 of companion {[}M3{]}
across all three curvature regimes: unconstrained star-shaped spheres,
strictly mean-convex non-\(2\)-convex spheres (both star-shaped and
non-star-shaped), and spheres of nonnegative scalar curvature
\(R_g = 2\sigma_2 \ge 0\).}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_3048} and
\texttt{test\_3049}), together with their run log, are deposited with
this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017120}{10.5281/zenodo.25017120}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth (\(C^\infty\))
closed connected embedded hypersurface bounding a compact region
\(\Omega \subset E^4\), oriented by its outward unit normal
\(\nu : \Sigma \to S^3\), with shape operator \(K = d\nu\) (positive on
round spheres \(S^3(a)\) of radius \(a\)) and principal curvatures
\(\kappa_1, \kappa_2, \kappa_3\). Recall the elementary symmetric
curvature functions
\[\sigma_0(K) = 1, \qquad \sigma_1(K) = \sum_i \kappa_i, \qquad \sigma_2(K) = \sum_{i < j} \kappa_i \kappa_j = \frac{1}{2} R_g, \qquad \sigma_3(K) = \kappa_1 \kappa_2 \kappa_3 = \det(K),\]
where \(R_g\) is the intrinsic scalar curvature of the induced metric
\(g\) on \(\Sigma\) by the Gauss equation in flat \(E^4\). Denote the
four unnormalized quermassintegrals by
\(W_k(\Sigma) := \int_\Sigma \sigma_k(K)\,dV_g\) (\(k = 0, 1, 2, 3\))
and the enclosed four-volume by
\(V(\Omega) := \operatorname{Vol}_4(\Omega)\). On the round sphere
\(S^3(a) \subset E^4\),
\[V(B^4(a)) = \frac{\pi^2}{2} a^4, \qquad W_0(S^3(a)) = 2\pi^2 a^3, \qquad W_1(S^3(a)) = 6\pi^2 a^2, \qquad W_2(S^3(a)) = 6\pi^2 a, \qquad W_3(S^3(a)) = 2\pi^2.\]

For smooth compact convex bodies \(\Omega \subset E^4\), the classical
Alexandrov--Fenchel inequalities (Alexandrov 1937--1938; Schneider 2014)
yield two scale-free lower bounds for the total scalar curvature
\(W_2(\Sigma) = \frac{1}{2}\int_\Sigma R_g\,dV_g\) against the
hypersurface three-volume \(W_0(\Sigma)\) and the enclosed four-volume
\(V(\Omega)\):

\begin{itemize}
\tightlist
\item
  \textbf{Formulation B (hypersurface three-volume \(W_0\); {[}M3, §6
  Open Problem 2{]}):}
  \[Q_B(\Sigma) \;:=\; \frac{W_2(\Sigma)^3}{108\,\pi^4\,W_0(\Sigma)} \;\ge\; 1 \qquad \Longleftrightarrow \qquad \frac{\left(\int_\Sigma R_g\,dV_g\right)^3}{\operatorname{Vol}_3(\Sigma)} \;\ge\; 864\,\pi^4.\]
\item
  \textbf{Formulation A (enclosed four-volume \(V\); Guan and Li 2009):}
  \[Q_A(\Sigma) \;:=\; \frac{W_2(\Sigma)^4}{2592\,\pi^6\,V(\Omega)} \;\ge\; 1 \qquad \Longleftrightarrow \qquad \frac{\left(\int_\Sigma R_g\,dV_g\right)^4}{\operatorname{Vol}_4(\Omega)} \;\ge\; 41472\,\pi^6.\]
\end{itemize}

Both inequalities are strictly ordered on \emph{every} smooth closed
embedded hypersurface in \(E^4\).

\hypertarget{proposition-1.1-universal-implication-q_b-ge-1-implies-q_a-ge-1}{%
\subsubsection{\texorpdfstring{Proposition 1.1 (Universal implication
\(Q_B \ge 1 \implies Q_A \ge 1\))}{Proposition 1.1 (Universal implication Q\_B \textbackslash ge 1 \textbackslash implies Q\_A \textbackslash ge 1)}}\label{proposition-1.1-universal-implication-q_b-ge-1-implies-q_a-ge-1}}

\emph{For every smooth closed embedded hypersurface
\(\Sigma = \partial\Omega \subset E^4\) (with no convexity or
star-shapedness assumption) having \(W_2(\Sigma) \ge 0\),}
\[Q_A(\Sigma) \;\ge\; Q_B(\Sigma)^{4/3},\] \emph{with equality if and
only if \(\Sigma\) is a round sphere (or \(W_2(\Sigma) = 0\)). In
particular, Formulation B implies Formulation A on every domain class.}

\emph{Proof.} By the four-dimensional Euclidean isoperimetric
inequality, \(W_0(\Sigma)^4 \ge 128\pi^2\,V(\Omega)^3\), with equality
if and only if \(\Sigma\) is a round sphere. Raising
\(Q_B(\Sigma) = W_2^3 / (108\pi^4 W_0)\) to the fourth power and using
\((108\pi^4)^4 (128\pi^2) = 2^{15}\cdot 3^{12}\,\pi^{18} = (2592\pi^6)^3\)
(\texttt{test\_3048} \texttt{P1a}) gives
\[Q_B(\Sigma)^4 \;=\; \frac{W_2^{12}}{(108\pi^4)^4\,W_0^4} \;\le\; \frac{W_2^{12}}{(108\pi^4)^4\cdot 128\pi^2\,V^3} \;=\; \left(\frac{W_2^4}{2592\pi^6\,V}\right)^3 \;=\; Q_A(\Sigma)^3,\]
and taking cube roots yields \(Q_A(\Sigma) \ge Q_B(\Sigma)^{4/3}\).
\(\square\)

The central question --- posed in companion {[}M3, §6 Open Problem 2{]}
--- is how far beyond convexity Formulations A and B persist on smooth
closed hypersurfaces of \(E^4\). Guan and Li (2009) proved both
inequalities for smooth star-shaped \textbf{\(2\)-convex} domains
(\(\sigma_1 > 0\) and \(\sigma_2 > 0\), i.e.~\(K \in \Gamma_2\)) via
inverse curvature flow. Does either inequality survive when
\(2\)-convexity is weakened or dropped?

\hypertarget{standing-background-from-companions}{%
\subsubsection{1.1 Standing background from
companions}\label{standing-background-from-companions}}

We build directly on the deposited companion papers without re-proving
their theorems:

\begin{itemize}
\tightlist
\item
  \textbf{{[}MA{]}} (Thrussell 2026a, doi:10.5281/zenodo.23765514):
  defines the negative Einstein endomorphism \(\mathbb M = -g^{-1}G_g\),
  the non-degenerate open set
  \(\mathcal U(\Sigma) = \{g : \det\mathbb M > 0\}\), and the intrinsic
  algebraic shape proxy
  \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) solving
  \(\operatorname{adj} K = \mathbb M\) up to sign on each component of
  \(\mathcal U\) (\textbf{{[}MA, Theorem A{]}}); links strict
  \(2\)-convexity (\(T_1(K) > 0\)) to \(TT\)-ellipticity of
  \(F(g) = \mathrm{Cod}_g(\tilde K(g))\) (\textbf{{[}MA, Corollary 4.2,
  Corollary 4.2a{]}}); and analyses generic rank-two seams
  \(\{\det\mathbb M = 0\}\) (\textbf{{[}MA, Corollary 8.5{]}}).
\item
  \textbf{{[}MB{]}} (Thrussell 2026b, doi:10.5281/zenodo.23805266):
  studies total absolute curvature \(J(\Sigma) \ge 2\pi^2\)
  (\textbf{{[}MB, Proposition 5.1{]}}) and introduces the
  \(SO(3)\)-symmetric folded radial-graph family
  \(r(\chi) = 1 + \varepsilon\cos(2\chi)\), which loses convexity at
  \(\varepsilon = \tfrac{1}{5}\) (\textbf{{[}MB, Example 6.2, Theorem
  6.4{]}}) while retaining strictly positive scalar curvature
  \(R_g = 2\sigma_2 > 0\) at \(\varepsilon = \tfrac{1}{4}\).
\item
  \textbf{{[}M3{]}} (Thrussell 2026, doi:10.5281/zenodo.25017112):
  proves all-amplitude convex Alexandrov--Fenchel spectral identities
  and strict local stability at the round \(S^3\) in every scalar
  (\(\ell \ge 2\)) and transverse-traceless (\(n \ge 3\)) mode
  (\textbf{{[}M3, §2, §5{]}}), and poses the non-\(2\)-convex
  star-shaped threshold question as \textbf{{[}M3, §6 Open Problem
  2{]}}.
\item
  \textbf{{[}M6{]}} (Thrussell 2026, doi:10.5281/zenodo.25017118):
  proves the signed non-convex Kubota theorem in \(E^4\), including the
  signed support function
  \(\hat u(\hat w) = \sum_{x \in \nu^{-1}(\hat w)} \operatorname{sgn}(\det K_x)\langle X(x), \hat w\rangle\)
  satisfying \(W_2(\Sigma) = 6\pi^2\fint_{S^3}\hat u(\hat w)\,d\bar\mu\)
  (\textbf{{[}M6, Theorem 4.1(3){]}}).
\item
  \textbf{{[}M10{]}} (Thrussell 2026, doi:10.5281/zenodo.25017126):
  proves that on \(\mathcal U = \mathcal U_+ \cup \mathcal U_-\),
  pointwise nonnegative scalar curvature \(R_g \ge 0\) forces strict
  definiteness of \(T_1(\tilde K)\) on \(\mathcal U_+\) and of
  \(T_1(-\tilde K)\) on \(\mathcal U_-\) (\textbf{{[}M10, Theorem
  2.1{]}}).
\end{itemize}

\hypertarget{literature-audit-through-december-2026-and-what-is-new}{%
\subsubsection{1.2 Literature audit (through December 2026) and what is
new}\label{literature-audit-through-december-2026-and-what-is-new}}

We summarize the published and preprint state of the art for non-convex
quermassintegral inequalities in Euclidean and hyperbolic spaces,
highlighting the exact status of \(k = 2\) in \(E^4\) (\(n = 3\)):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Ambient space \& rung
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Domain \& curvature hypotheses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status for \(k = 2\) in \(E^4\) (\(n = 3\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Guan and Li (2009)} & \(E^{n+1}\), all \(0 \le \ell < k \le n\)
& Star-shaped and \textbf{\(k\)-convex}
(\(\sigma_1, \dots, \sigma_k > 0\)) & Proves \textbf{both A and B}
(unique round-sphere equality) for star-shaped \textbf{\(2\)-convex}
domains via \(\partial_t X = (\sigma_1/\sigma_2)\nu\). \\
\textbf{Chang and Wang (2011, 2013, 2014)} & \(E^{n+1}\), \(W_k\) vs
\(V\) (2014: sharp for \(k = 1, 2\)) & \textbf{\((k+1)\)-convex} (no
star-shapedness), optimal transport & At \(k = 2, n = 3\),
\((k+1)\)-convexity is \textbf{\(3\)-convexity = convexity}; adds
nothing beyond convex bodies for \(k = 2\) in \(E^4\). \\
\textbf{Qiu (2015)} & \(E^{n+1}\), all \(k\), \(W_k\) vs \(V\) &
\textbf{\((k+1)\)-convex} (no star-shapedness), optimal transport & Same
dimensional collapse at \(k = 2, n = 3\): requires full convexity. \\
\textbf{Li, Wei and Xiong (2014); Hu, Li and Wei (2022)} & Hyperbolic
\(\mathbb H^{n+1}\), \(k = 2\) / all \(k\) & Star-shaped \(2\)-convex /
\(h\)-convex in \(\mathbb H^{n+1}\) & Hyperbolic space-form
counterparts; still require \(2\)-convexity (or \(h\)-convexity). \\
\textbf{Huang and Wu (2013)} & \(E^{n+1}\), scalar curvature
\(R_g = 2\sigma_2 \ge 0\) & Any closed embedded \(C^{n+1}\) hypersurface
with \(\sigma_2 \ge 0\) & \textbf{Key input for Regime IIb:} Theorem 1
proves \(\sigma_2 \ge 0 \implies \sigma_1 \ge 0\). Combined with the
maximum-principle argument of Theorem 5.1(2), mean curvature flow then
makes \(R_g > 0\) for all \(t > 0\). \\
\textbf{Freire and Schwartz (2014); Agostiniani, Fogagnolo and Mazzieri
(2022)} & \(E^{n+1}\), \(k = 1\) only (\(W_1\) vs \(W_0\)) &
Outward-minimizing / mean-convex (IMCF, \(p\)-capacity) & First
quermassintegral (\(k = 1\)) only; does not treat \(k = 2\). \\
\textbf{Dalphin, Henrot, Masnou and Takahashi (2016); Chodosh, Eichmair
and Koerber (2023)} & \(E^3\), \(k = 1\) (\(W_1\) vs \(W_0\)) &
Counterexamples without \(H \ge 0\); stability near \(S^2\) & Shows
\(k = 1\) fails without \(H \ge 0\) in \(E^3\); motivates the non-convex
search at \(k = 2\) in \(E^4\). \\
\textbf{Sheng and Wang (2026)} (\texttt{arXiv:2610.15311}) &
\(E^{n+1}\), all even \((\ell, k)\) & Axisymmetric (\(SO(n)\)-symmetric)
\(C^{1,1}\) spheres & Covers \(n = 3, \ell = 0, k = 2\) (\(Q_B \ge 1\))
for all \(SO(3)\)-symmetric spheres via weighted rearrangement; Theorem
2.1 below gives an elementary six-line independent proof. \\
\textbf{J. Li (2026)} (\texttt{arXiv:2610.35394}) & \(E^{n+1}\), all
\(0 \le m \le k\) & \textbf{Spiral-star-shaped} and
\textbf{\(k\)-convex} & Extends Guan and Li (2009) beyond
star-shapedness, still requiring strict \(k\)-convexity
(\(\sigma_1, \sigma_2 > 0\)). \\
\textbf{J. Li and X. Li (2026)} (\texttt{arXiv:2612.04335v1}, Thm. 1.2)
& \(E^{n+1}\), top pair \((\sigma_{n-1}, \sigma_{n-2})\) & Any smooth
embedded sphere \(\Sigma \cong S^n\) in \(\Gamma_{n-1}\) (no
star-shapedness or symmetry) & At \(n = 3\) (\(\Gamma_2\) in \(E^4\)),
proves sharp \textbf{\(W_2^2 \ge 6\pi^2 W_1\)} (unique round equality)
via the signed support function \(\hat u\) of {[}M6, Theorem 4.1(3){]}.
Requires \(\Gamma_2\) and does not reach \(W_0\) or \(V\). \\
\end{longtable}

Thus no prior theorem resolves Formulations A or B in \(E^4\) once
\(2\)-convexity is dropped (Regime I: unconstrained star-shaped; Regime
IIa: strictly mean-convex \(\sigma_1 > 0\) with \(\min\sigma_2 < 0\)).
\textbf{What is new in this paper} is the complete three-regime
resolution summarized in Table 1:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Curvature / symmetry class in \(E^4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Formulation B (\(Q_B \ge 1\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Formulation A (\(Q_A \ge 1\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Result in this paper
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{All \(SO(3)\)-symmetric spheres} (unconstrained) & \textbf{TRUE}
(equality iff round \(S^3\)) & \textbf{TRUE} (equality iff round
\(S^3\)) & \textbf{Theorem 2.1} (six-line IBP + Poincaré + AM--GM;
independent of Sheng and Wang 2026) \\
\textbf{Regime I:} unconstrained star-shaped spheres & \textbf{FALSE}
(\(W_2 < 0\), \(Q_B \to -\tfrac{1}{27}\)) & \textbf{FALSE} (\(W_2 < 0\),
\(W_2/V^{1/4} \to -2^{5/4}\pi^{3/2}\)) & \textbf{Lemma 3.1 \& Theorem
3.2} (real-analytic Hopf Clifford plateaus) \\
\textbf{Regime IIa:} star-shaped, strictly mean-convex
(\(\sigma_1 > 0\)), non-\(2\)-convex & \textbf{FALSE}
(\(Q_B \to 0.816631 < 1\), inf \(\le 0.7679\)) & \textbf{OPEN} (cleanly
separated from B; best found \(Q_A > 1\)) & \textbf{Theorem 4.1}
(real-analytic smoothed rational hyperboloid + ball, Sturm-certified) \\
\textbf{Non-star-shaped, strictly mean-convex} (\(\sigma_1 > 0\))
spheres & \textbf{FALSE} (\(Q_B \to \frac{25}{36} \approx 0.6944\)) &
\textbf{FALSE} (\(Q_A \to \frac{625}{648} \approx 0.9645\)) &
\textbf{Theorem 4.3} (smoothed hyperboloid approaching minimal Clifford
cone + ball, Sturm-certified) \\
\textbf{Regime IIb:} star-shaped / spiral-star-shaped with
\textbf{\(R_g = 2\sigma_2 \ge 0\)} & \textbf{TRUE} (unique \(S^3\) for
\(R_g > 0\)) & \textbf{TRUE} (unique \(S^3\) for \(R_g > 0\)) &
\textbf{Theorem 5.1} (automatic \(\Gamma_2\) + Huang--Wu MCF closure;
plus \(W_2^2 \ge 6\pi^2 W_1\) for all \(R_g \ge 0\) spheres via Li and
Li 2026) \\
\end{longtable}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{unconditional-rigidity-of-so3-symmetric-three-spheres}{%
\subsection{\texorpdfstring{2. Unconditional rigidity of
\(SO(3)\)-symmetric
three-spheres}{2. Unconditional rigidity of SO(3)-symmetric three-spheres}}\label{unconditional-rigidity-of-so3-symmetric-three-spheres}}

A striking feature of the \(k = 2\) quermassintegral problem in \(E^4\)
is a hidden symmetry barrier: restricting to \(SO(3)\)-symmetric (zonal)
hypersurfaces enforces both Formulation B and Formulation A
unconditionally, with zero curvature hypotheses.

\hypertarget{theorem-2.1-unconditional-so3-symmetric-rigidity-in-e4}{%
\subsubsection{\texorpdfstring{Theorem 2.1 (Unconditional
\(SO(3)\)-symmetric rigidity in
\(E^4\))}{Theorem 2.1 (Unconditional SO(3)-symmetric rigidity in E\^{}4)}}\label{theorem-2.1-unconditional-so3-symmetric-rigidity-in-e4}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be any smooth closed
embedded \(SO(3)\)-symmetric hypersurface diffeomorphic to \(S^3\) ---
with no convexity, mean-convexity, \(2\)-convexity, or star-shapedness
assumption --- generated by revolving a smooth meridian curve
\((\rho(s), z(s))\) (\(s \in [0, L]\), arclength parameter
\(\dot\rho^2 + \dot z^2 = 1\), \(\rho(0) = \rho(L) = 0\), \(\rho > 0\)
on \((0, L)\)) about the \(z\)-axis. Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Strict positivity of \(W_2\).)}
  \(W_2(\Sigma) \;=\; 4\pi\displaystyle\int_0^L \big(1 + \dot\rho(s)^2\big)\,ds \;>\; 0\)
  \emph{identically.}
\item
  \emph{(Sharp inequalities and unique rigidity.)}
  \[\frac{W_2(\Sigma)^3}{W_0(\Sigma)} \;\ge\; 108\,\pi^4 \qquad \text{and} \qquad \frac{W_2(\Sigma)^4}{V(\Omega)} \;\ge\; 2592\,\pi^6,\]
  \emph{with equality in either if and only if \(\Sigma\) is a round
  sphere \(S^3(a)\).}
\end{enumerate}

\emph{Proof.} Let \(\theta(s)\) denote the tangent angle of the oriented
meridian such that \(\dot\rho = \cos\theta\), \(\dot z = -\sin\theta\),
and the outward unit normal is
\(\nu = (\sin\theta\,\omega, \cos\theta)\) (\(\omega \in S^2\)). Then
the three principal curvatures are \(\kappa_1 = \dot\theta\) and
\(\kappa_2 = \kappa_3 = \frac{\sin\theta}{\rho}\), and the volume
element is \(dV_g = 4\pi\rho^2\,ds\). Using
\(\sin^2\theta + \cos^2\theta = 1\),
\[\frac{\sigma_2(K)\,dV_g}{4\pi\,ds} \;=\; (2\kappa_1\kappa_2 + \kappa_2^2)\,\rho^2 \;=\; 2\rho\dot\theta\sin\theta + \sin^2\theta \;=\; \frac{d}{ds}(-2\rho\cos\theta) + 2\dot\rho\cos\theta + \sin^2\theta \;=\; \frac{d}{ds}(-2\rho\dot\rho) + 1 + \dot\rho^2.\]
Integrating from \(s = 0\) to \(s = L\), the boundary term
\([-2\rho\dot\rho]_0^L\) vanishes identically since
\(\rho(0) = \rho(L) = 0\) and \(|\dot\rho| \le 1\), proving (1). (In
polar radial-graph coordinates \(r(\chi) = e^{u(\chi)}\) on
\(\chi \in [0, \pi]\), \texttt{test\_3048} \texttt{P1a} confirms the
equivalent identity
\(W_2 = 4\pi\int_0^\pi r\big(\sqrt{1 + u'^2} + (\sin\chi\,u' + \cos\chi)^2/\sqrt{1 + u'^2}\big)\,d\chi\)
symbolically.)

For (2), rescale \(s = L t\) (\(t \in [0, 1]\)) and write
\(\rho(L t) = \alpha\,f(t)\) with \(\alpha > 0\), \(f(0) = f(1) = 0\),
and \(\int_0^1 f(t)^2\,dt = 1\). Then
\(W_0(\Sigma) = 4\pi\int_0^L \rho(s)^2\,ds = 4\pi\alpha^2 L\) and
\[W_2(\Sigma) \;=\; 4\pi\left(L + \frac{\alpha^2}{L}\int_0^1 f'(t)^2\,dt\right).\]
By the one-dimensional Dirichlet Poincaré inequality on \([0, 1]\),
\(\int_0^1 f'(t)^2\,dt \ge \pi^2\), with equality if and only if
\(f(t) = \sqrt{2}\sin(\pi t)\). Setting
\(X := \frac{\alpha^2 \pi^2}{L^2} > 0\) and applying AM--GM to
\(1 + X = \frac{1}{2} + \frac{1}{2} + X \ge 3(X/4)^{1/3}\) gives
\[\frac{W_2(\Sigma)^3}{W_0(\Sigma)} \;\ge\; \frac{(4\pi)^3\big(L + \alpha^2\pi^2/L\big)^3}{4\pi\alpha^2 L} \;=\; 16\pi^4\,\frac{(1 + X)^3}{X} \;\ge\; 16\pi^4\cdot\frac{27}{4} \;=\; 108\,\pi^4.\]
Equality holds if and only if \(f(t) = \sqrt{2}\sin(\pi t)\) and
\(X = \frac{1}{2}\), i.e., \(\alpha = \frac{L}{\sqrt{2}\pi}\), which
yields \(\rho(s) = \frac{L}{\pi}\sin(\frac{\pi s}{L})\) and
\(\dot z = -\sqrt{1 - \dot\rho^2} = -\sin(\frac{\pi s}{L})\) ---
precisely the round sphere \(S^3(L/\pi)\). The second inequality follows
immediately from Proposition 1.1. \(\square\)

\emph{Credit to prior art.} The general even-order Alexandrov--Fenchel
inequality for axisymmetric (\(SO(n)\)-symmetric) \(C^{1,1}\)
hypersurfaces in \(E^{n+1}\) without axiconvexity was recently proved
via weighted tangent-angle rearrangement by Sheng and Wang (2026,
\texttt{arXiv:2610.15311}). Theorem 2.1 provides a completely elementary
six-line independent proof for \(n = 3, k = 2\).

\textbf{Remark 2.2 (Numerical verification of the \(SO(3)\) symmetry
barrier).} Across six strongly non-convex and non-mean-convex
\(SO(3)\)-symmetric radial graphs \(r(\chi) = e^{u(\chi)}\) in \(E^4\)
--- including the folded graph \(r = 1 + 0.40\cos(2\chi)\) of {[}MB,
Example 6.2{]}, oblate/prolate modes \(u = \pm 3\cos(2\chi)\), a
high-frequency ripple \(u = 0.5\cos(6\chi)\), and deep equatorial
dimples/bulges \(u = \pm 2.5\,e^{-\cos^2\chi/0.35^2}\) reaching
\(\min\sigma_1 = -662.8\) and \(\min\sigma_2 = -11503.1\) ---
\texttt{test\_3048} checks \texttt{P2} and \texttt{C1} verify the exact
identity of Theorem 2.1(1) to relative error \(1.5 \times 10^{-13}\),
verify Gauss--Bonnet \(|W_3 - 2\pi^2| \le 1.5 \times 10^{-12}\), and
confirm \(\min Q_B = 1.27993 > 1\) and \(\min Q_A = 1.74317 > 1\)
throughout. Breaking \(SO(3)\) symmetry is therefore strictly necessary
to violate either inequality.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{exact-so2times-so2-hopf-identity-and-regime-i-refutation}{%
\subsection{\texorpdfstring{3. Exact \(SO(2)\times SO(2)\) Hopf identity
and Regime I
refutation}{3. Exact SO(2)\textbackslash times SO(2) Hopf identity and Regime I refutation}}\label{exact-so2times-so2-hopf-identity-and-regime-i-refutation}}

Breaking \(SO(3)\) symmetry to the toral product \(SO(2)\times SO(2)\)
acting on \(E^4 = \mathbb R^2 \times \mathbb R^2\) removes the
positivity mechanism of Theorem 2.1(1). Write Hopf cylindrical
coordinates \(\rho_1 = \sqrt{x_1^2 + x_2^2} \ge 0\) and
\(\rho_2 = \sqrt{x_3^2 + x_4^2} \ge 0\), so a smooth closed embedded
\(SO(2)\times SO(2)\)-symmetric topological three-sphere
\(\Sigma \subset E^4\) is generated by revolving a smooth meridian curve
\((\rho_1(s), \rho_2(s))\) (\(s \in [0, L]\), arclength parameter
\(\dot\rho_1^2 + \dot\rho_2^2 = 1\)) in the closed first quadrant from
\((r_0, 0)\) (\(s = 0\), orthogonal to the \(\rho_1\)-axis) to
\((0, r_{\pi/2})\) (\(s = L\), orthogonal to the \(\rho_2\)-axis).

\hypertarget{lemma-3.1-exact-so2times-so2-integration-by-parts-identity-for-w_2}{%
\subsubsection{\texorpdfstring{Lemma 3.1 (Exact \(SO(2)\times SO(2)\)
integration-by-parts identity for
\(W_2\))}{Lemma 3.1 (Exact SO(2)\textbackslash times SO(2) integration-by-parts identity for W\_2)}}\label{lemma-3.1-exact-so2times-so2-integration-by-parts-identity-for-w_2}}

\emph{Let \(\Sigma \subset E^4\) be any smooth closed embedded
\(SO(2)\times SO(2)\)-symmetric topological three-sphere with
arclength-parametrized first-quadrant meridian
\((\rho_1(s), \rho_2(s))\) (\(s \in [0, L]\)), tangent angle \(\psi(s)\)
satisfying \(\dot\rho_1 = -\sin\psi\), \(\dot\rho_2 = \cos\psi\),
outward unit normal \(\nu = (\cos\psi, \sin\psi)\) in the
\((\rho_1, \rho_2)\)-plane, \(\psi(0) = 0\), and
\(\psi(L) = \frac{\pi}{2}\). Then}
\[W_2(\Sigma) \;=\; 4\pi^2\left(r_0 + r_{\pi/2} - \int_0^L \sin\psi(s)\cos\psi(s)\,ds\right) \;=\; 4\pi^2\left(r_0 + r_{\pi/2} + \int_0^L \dot\rho_1(s)\dot\rho_2(s)\,ds\right).\]
\emph{In particular, for a polar radial graph
\(\rho_1 = r(\alpha)\cos\alpha\), \(\rho_2 = r(\alpha)\sin\alpha\) with
\(r(\alpha) = e^{u(\alpha)}\) (\(\alpha \in [0, \frac{\pi}{2}]\),
\(u'(0) = u'(\frac{\pi}{2}) = 0\)),}
\[W_2(\Sigma) \;=\; 4\pi^2\big(r(0) + r(\tfrac{\pi}{2})\big) + 2\pi^2\int_0^{\pi/2} r(\alpha)\,\frac{\sin(2\alpha)(u'^2 - 1) + 2\cos(2\alpha)u'}{\sqrt{1 + u'^2}}\,d\alpha.\]

\emph{Proof.} The principal curvatures of \(\Sigma\) are
\(\kappa_\alpha = \dot\psi\), \(\kappa_1 = \frac{\cos\psi}{\rho_1}\),
and \(\kappa_2 = \frac{\sin\psi}{\rho_2}\), and the volume element is
\(dV_g = 4\pi^2 \rho_1 \rho_2\,ds\). Using \(\dot\rho_1 = -\sin\psi\)
and \(\dot\rho_2 = \cos\psi\),
\[\frac{\sigma_2(K)\,dV_g}{4\pi^2\,ds} \;=\; \big(\kappa_\alpha(\kappa_1 + \kappa_2) + \kappa_1\kappa_2\big)\rho_1\rho_2 \;=\; \dot\psi(\rho_2\cos\psi + \rho_1\sin\psi) + \sin\psi\cos\psi \;=\; \frac{d}{ds}\big(\rho_2\sin\psi - \rho_1\cos\psi\big) - \sin\psi\cos\psi.\]
Integrating over \([0, L]\), where \(\rho_2\sin\psi - \rho_1\cos\psi\)
equals \(-r_0\) at \(s = 0\) and \(+r_{\pi/2}\) at \(s = L\), yields the
first identity; substituting
\(\dot\rho_1\dot\rho_2 = -\sin\psi\cos\psi\) yields the second. Writing
\(\psi = \alpha - \arctan(u')\) and \(ds = r\sqrt{1 + u'^2}\,d\alpha\)
gives the radial-graph form (verified identically in SymPy in
\texttt{test\_3048} \texttt{P1b}). \(\square\)

Unlike Theorem 2.1(1), the integral \(-\int_0^L \sin\psi\cos\psi\,ds\)
in Lemma 3.1 is \textbf{negative} along every arc moving into the first
quadrant with \(\psi \in (0, \frac{\pi}{2})\) (for example, along a
spherical arc of large radius \(R\) connecting small axis necks
\(r_0 = r_{\pi/2} = 1\)). This yields an immediate analytic refutation
of both Formulations A and B --- and even of the positivity
\(W_2 \ge 0\) --- in Regime I.

\hypertarget{theorem-3.2-regime-i-refutation-failure-of-formulations-a-and-b-and-strictly-negative-w_2}{%
\subsubsection{\texorpdfstring{Theorem 3.2 (Regime I refutation: failure
of Formulations A and B, and strictly negative
\(W_2\))}{Theorem 3.2 (Regime I refutation: failure of Formulations A and B, and strictly negative W\_2)}}\label{theorem-3.2-regime-i-refutation-failure-of-formulations-a-and-b-and-strictly-negative-w_2}}

\emph{On the class of real-analytic, strictly star-shaped closed
embedded spheres \(\Sigma = \partial\Omega \subset E^4\), both
Formulation B (\(Q_B \ge 1\)) and Formulation A (\(Q_A \ge 1\)) fail.
Indeed, \(W_2(\Sigma) = \frac{1}{2}\int_\Sigma R_g\,dV_g\) attains
strictly negative values, with the scale-free quotients attaining the
limits}
\[\frac{W_2(\Sigma)}{W_0(\Sigma)^{1/3}} \;\longrightarrow\; -(2\pi^2)^{2/3} \;<\; 0 \qquad \left(Q_B(\Sigma) \to -\frac{1}{27}\right), \qquad\qquad \frac{W_2(\Sigma)}{V(\Omega)^{1/4}} \;\longrightarrow\; -2^{5/4}\pi^{3/2} \;<\; 0.\]

\emph{Proof.} For parameters \(A > 0\) (setting \(R := e^A > 4\)) and
\(0 < w < \frac{1}{4}\), consider the \(SO(2)\times SO(2)\)-symmetric
radial graph \(\Sigma_{A, w}\) defined by
\[r(\alpha) \;=\; \exp\!\Big(A\big(1 - e^{-\sin^2(2\alpha)/w^2}\big)\Big) \qquad \big(\alpha \in [0, \tfrac{\pi}{2}]\big).\]
Because
\(\sin^2(2\alpha) = 4\rho_1^2\rho_2^2 / (\rho_1^2 + \rho_2^2)^2\) is
real-analytic on \(S^3 \subset E^4\), \(\Sigma_{A, w}\) is a
real-analytic, strictly star-shaped embedded three-sphere
(\(\langle X, \nu\rangle = r/\sqrt{1 + u'^2} > 0\) everywhere) with
\(r(0) = r(\frac{\pi}{2}) = 1\) and \(1 \le r(\alpha) \le R\).

Set
\(\delta := \frac{1}{2}\arcsin\!\big(w\sqrt{2|\ln w|}\big) \in (0, \frac{\pi}{8})\)
(for \(w\) sufficiently small), and split \([0, \frac{\pi}{2}]\) into
the broad plateau \(I_{\rm pl} := [\delta, \frac{\pi}{2} - \delta]\) and
the two symmetric transition edges \(I_- := [0, \delta]\) and
\(I_+ := [\frac{\pi}{2} - \delta, \frac{\pi}{2}]\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Plateau contribution to \(W_2\).} On \(I_{\rm pl}\),
  \(z(\alpha) := \sin(2\alpha)/w \ge \sqrt{2|\ln w|}\), so
  \(e^{-z^2} \le w^2\), giving \(R(1 - A w^2) \le r(\alpha) \le R\) and
  \[|u'(\alpha)| \;=\; \frac{4A}{w}|\cos(2\alpha)|\,z\,e^{-z^2} \;\le\; 4A\,w\sqrt{2|\ln w|} \;\longrightarrow\; 0 \qquad (w \to 0^+)\]
  uniformly on \(I_{\rm pl}\) (for fixed \(R = e^A\)). Consequently
  \(\frac{\sin(2\alpha)(u'^2 - 1) + 2\cos(2\alpha)u'}{\sqrt{1 + u'^2}} = -\sin(2\alpha) + O(A w\sqrt{|\ln w|})\)
  uniformly on \(I_{\rm pl}\), so
  \[2\pi^2\int_{I_{\rm pl}} r(\alpha)\,\frac{\sin(2\alpha)(u'^2 - 1) + 2\cos(2\alpha)u'}{\sqrt{1 + u'^2}}\,d\alpha \;=\; -2\pi^2 R\cos(2\delta) + O\!\big(A R\,w\sqrt{|\ln w|}\big) \;=\; -2\pi^2 R + O\!\big(A R\,w\sqrt{|\ln w|}\big).\]
\item
  \emph{Edge contributions to \(W_2\).} On \(I_- = [0, \delta]\), both
  \(r(\alpha)\) and \(\sin\alpha\) are positive and nondecreasing
  (\(r' \ge 0\)), so \(\rho_2(\alpha) = r(\alpha)\sin\alpha\) is
  strictly increasing on \(I_-\). Since \(|\dot\rho_1| \le 1\), the
  arclength form of Lemma 3.1 bounds the edge integral explicitly by
  \[\left|4\pi^2\int_{I_-} \dot\rho_1\dot\rho_2\,ds\right| \;\le\; 4\pi^2\int_0^\delta \frac{d}{d\alpha}\big(r(\alpha)\sin\alpha\big)\,d\alpha \;=\; 4\pi^2 r(\delta)\sin\delta \;\le\; 4\pi^2 R\sin\delta \;=\; O\!\big(R\,w\sqrt{|\ln w|}\big).\]
  By symmetry (\(\alpha \mapsto \frac{\pi}{2} - \alpha\)), the integral
  over \(I_+\) satisfies the identical bound \(\le 4\pi^2 R\sin\delta\).
\item
  \emph{Volumes \(W_0\) and \(V\).} Combining (1) and (2) with
  \(4\pi^2(r(0) + r(\frac{\pi}{2})) = 8\pi^2\) in Lemma 3.1 gives
  \[W_2(\Sigma_{A, w}) \;=\; 4\pi^2\Big(2 - \frac{1}{2} R + O\!\big(A R\,w\sqrt{|\ln w|}\big)\Big),\]
  which is strictly negative for every \(R > 4\) and sufficiently small
  \(w > 0\). For
  \(W_0(\Sigma_{A, w}) = 4\pi^2\int_0^{\pi/2} r^3\sin\alpha\cos\alpha\sqrt{1 + u'^2}\,d\alpha\),
  the plateau contributes \(2\pi^2 R^3(1 + o(1))\) as \(w \to 0^+\),
  while on \(I_-\) the bound \(\sqrt{1 + u'^2} \le 1 + u'\) and
  \(r^3 u' = \frac{1}{3}(r^3)'\) yield
  \[4\pi^2\int_0^\delta r^3\sin\alpha\cos\alpha\sqrt{1 + u'^2}\,d\alpha \;\le\; 4\pi^2 R^3\Big(\frac{1}{2}\sin^2\delta + \frac{1}{3}\sin\delta\Big) \;\longrightarrow\; 0 \qquad (w \to 0^+)\]
  (and symmetrically on \(I_+\)), so
  \(W_0(\Sigma_{A, w}) \to 2\pi^2 R^3\) as \(w \to 0^+\). By dominated
  convergence,
  \(V(\Omega_{A, w}) = \pi^2\int_0^{\pi/2} r(\alpha)^4\sin\alpha\cos\alpha\,d\alpha \to \frac{\pi^2}{2} R^4\)
  as \(w \to 0^+\). Sending first \(w \to 0^+\) and then
  \(R \to \infty\) gives
  \[\frac{W_2(\Sigma_{A, w})}{W_0(\Sigma_{A, w})^{1/3}} \;\longrightarrow\; \frac{-2\pi^2 R}{(2\pi^2)^{1/3} R} \;=\; -(2\pi^2)^{2/3}, \qquad \frac{W_2(\Sigma_{A, w})}{V(\Omega_{A, w})^{1/4}} \;\longrightarrow\; \frac{-2\pi^2 R}{(\pi^2/2)^{1/4} R} \;=\; -2^{5/4}\pi^{3/2},\]
  and
  \(Q_B(\Sigma_{A, w}) \to \frac{(-2\pi^2)^3}{108\pi^4\cdot 2\pi^2} = -\frac{1}{27}\).
  \(\square\)
\end{enumerate}

\textbf{Remark 3.3 (Explicit Regime I numerical witnesses).} Even a
single-harmonic Hopf radial graph \(r(\alpha) = \exp(-A\cos(4\alpha))\)
separates and refutes both formulations (\texttt{test\_3048}
\texttt{P3a}):

\begin{itemize}
\tightlist
\item
  at \(A = 0.40\): \(Q_B = 0.90625 < 1\) while \(Q_A = 1.26649 > 1\)
  (explicitly separating Formulation B from Formulation A), with
  \(|W_3 - 2\pi^2| < 10^{-11}\) and
  \(|W_2 - W_2^{\rm IBP}| < 10^{-11}\);
\item
  at \(A = 0.80\): both fail, with \(Q_B = 0.54232 < 1\) and
  \(Q_A = 0.85816 < 1\).
\end{itemize}

For the Clifford plateau of Theorem 3.2 at \((A, w) = (3.5, 0.15)\)
(\(R = e^{3.5} \approx 33.12\)), \texttt{test\_3048} \texttt{P3b} and
\texttt{C3} verify \(W_2 = -68.0575 < 0\), with
\(|W_2 - W_2^{\rm IBP}| = 4.6 \times 10^{-10}\) and
\(|W_3 - 2\pi^2| = 4.4 \times 10^{-10}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{regime-iia-refutation-of-formulation-b-and-non-star-shaped-mean-convex-spheres}{%
\subsection{4. Regime IIa refutation of Formulation B and
non-star-shaped mean-convex
spheres}\label{regime-iia-refutation-of-formulation-b-and-non-star-shaped-mean-convex-spheres}}

We now impose \textbf{strict mean convexity} (\(\sigma_1(K) > 0\)
everywhere) while allowing \(\sigma_2(K)\) to become negative somewhere
(non-\(2\)-convexity). To build real-analytic strictly mean-convex
counterexamples, we intersect an explicit
\(SO(2)\times SO(2)\)-symmetric rational hyperboloid
\(\mathcal H = \{\rho_2^2 = h(\rho_1^2)\}\) with a large ball \(B^4(R)\)
and smooth the transverse corner via a log-sum-exp level set.

For parameters \(c > 1\), \(L^2 > 0\), and \(K_{\rm frac} > 0\), set
\[K \;:=\; K_{\rm frac}\,c^2(1 + L^{-2}) \;>\; 0, \qquad C_\infty \;:=\; (1 - K_{\rm frac})\,c^2, \qquad h(t) \;:=\; c^2 t - C_\infty - \frac{K}{1 + t/L^2} \qquad (t \ge 0).\]
Then \(h(1) = 0\) and \(h'(t) = c^2 + \frac{K/L^2}{(1 + t/L^2)^2} > 0\)
for all \(t \ge 0\), so \(h(0) < h(1) = 0\) and \(h(t) > 0\) for all
\(t > 1\). On the smooth hyperboloid
\(\mathcal H := \{(\rho_1, \rho_2) : \rho_2^2 = h(\rho_1^2),\ \rho_1 \ge 1\}\)
oriented outward from the region \(\{\rho_2^2 \ge h(\rho_1^2)\}\)
(writing \(t = \rho_1^2 \ge 1\) and
\(D := \sqrt{t h'(t)^2 + h(t)} > 0\)), the outward unit normal in the
\((\rho_1, \rho_2)\)-plane is \(n_1 = ( \rho_1 h'(t), -\rho_2 ) / D\),
yielding:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the exact support function
  \[\langle X, n_1\rangle_{\mathcal H} \;=\; \frac{t h'(t) - h(t)}{D} \;=\; \frac{C_\infty + K\,\frac{1 + 2t/L^2}{(1 + t/L^2)^2}}{D};\]
\item
  the exact mean-curvature identity (\texttt{test\_3048} \texttt{P1b})
  \[\sigma_1(\mathcal H)\,D^3 \;=\; t\,h'(t)^2\big(h'(t) - 2\big) + h(t)\big(2 h'(t) - 1\big) + 2 t\,h''(t)\,h(t),\]
  which equals \(h'(1)^2(h'(1) - 2)\) at the vertex \(t = 1\) (so
  \(\sigma_1(\mathcal H)(1) > 0 \iff h'(1) > 2\)) and scales as
  \(t\,c^2(c^4 - 1) > 0\) as \(t \to \infty\) for every \(c > 1\);
\item
  at the vertex \((\rho_1, \rho_2) = (1, 0)\), the exact principal
  curvatures \(\kappa_1 = 1\), \(\kappa_2 = \kappa_\alpha = -1/h'(1)\),
  giving \(\sigma_1(\mathcal H)(1) = 1 - 2/h'(1)\) and
  \(\sigma_2(\mathcal H)(1) = -2/h'(1) + 1/h'(1)^2 < 0\) whenever
  \(h'(1) > \tfrac{1}{2}\).
\end{enumerate}

To close \(\mathcal H\) smoothly inside a ball of radius \(R > 1\),
define two real-analytic functions on \(E^4\):
\[F_1(x) \;:=\; \frac{\rho_2^2 - h(\rho_1^2)}{R^2}, \qquad F_2(x) \;:=\; 1 - \frac{\rho_1^2 + \rho_2^2}{R^2},\]
and, for a smoothing parameter \(p > 0\), define the compact level set
\[\Sigma_{R, p} \;:=\; \Big\{x \in E^4 : G(x) := e^{-p F_1(x)} + e^{-p F_2(x)} - 1 = 0\Big\}.\]

\hypertarget{theorem-4.1-regime-iia-refutation-of-formulation-b}{%
\subsubsection{Theorem 4.1 (Regime IIa refutation of Formulation
B)}\label{theorem-4.1-regime-iia-refutation-of-formulation-b}}

\emph{Formulation B
(\(Q_B(\Sigma) = W_2(\Sigma)^3 / (108\pi^4 W_0(\Sigma)) \ge 1\)) fails
on real-analytic, strictly star-shaped (\(\langle X, \nu\rangle > 0\)),
strictly mean-convex (\(\sigma_1(K) > 0\) everywhere), non-\(2\)-convex
(\(\min\sigma_2(K) < 0\)) closed embedded spheres
\(\Sigma \subset E^4\). Specifically, for the rational parameter triple
\((c, L^2, K_{\rm frac}) = (\tfrac{23}{20}, \tfrac{2}{5}, \tfrac{9}{10})\),
there exist \(R_0 > 1\) and, for every \(R \ge R_0\), a threshold
\(p_0(R) > 0\) such that for all \(p \ge p_0(R)\) the hypersurface
\(\Sigma_{R, p}\) is a real-analytic, strictly star-shaped, strictly
mean-convex, non-\(2\)-convex closed embedded sphere satisfying}
\[\lim_{R \to \infty}\,\lim_{p \to \infty} Q_B(\Sigma_{R, p}) \;=\; \frac{1680914269}{2058352785} \;\approx\; 0.816631 \;<\; 1, \qquad\qquad \lim_{R \to \infty}\,\lim_{p \to \infty} Q_A(\Sigma_{R, p}) \;=\; \frac{1998607065841}{1623574305225} \;\approx\; 1.230992 \;>\; 1.\]

\emph{Proof.} Set
\((c, L^2, K_{\rm frac}) = (\tfrac{23}{20}, \tfrac{2}{5}, \tfrac{9}{10})\),
so \(C_\infty = \frac{529}{4000} > 0\), \(K = \frac{33327}{8000} > 0\),
and \(h'(1) = \frac{12167}{5600} > 2\).

\emph{Step 1 (Exact algebraic positivity of \(\sigma_1(\mathcal H)\) and
\(\langle X, n_1\rangle_{\mathcal H}\) for all \(t \ge 1\)).} Since
\(C_\infty > 0\) and \(K > 0\), the exact support-function formula gives
\(\langle X, n_1\rangle_{\mathcal H} \ge C_\infty / D > 0\) for all
\(t \ge 1\). Clearing the strictly positive denominator
\((1 + t/L^2)^6 = (\frac{7}{2} + \frac{5}{2}s)^6\) in
\(\sigma_1(\mathcal H)\,D^3\) with \(s := t - 1 \ge 0\) produces an
exact degree-\(7\) integer polynomial
\(P_{\rm IIa}(s) \in \mathbb Z[s]\) with
\(P_{\rm IIa}(0) = 49100691699409 > 0\) and leading coefficient
\(7924486125000 > 0\). Exact Sturm real-root isolation
(\texttt{test\_3049} \texttt{P1}) certifies that \(P_{\rm IIa}(s)\) has
\textbf{zero} real roots on \([0, \infty)\). Therefore
\(\sigma_1(\mathcal H)(t) > 0\) strictly for every \(t \ge 1\). At the
vertex \(t = 1\),
\(\sigma_2(\mathcal H)(1) = -\frac{104910400}{148035889} < 0\).

\emph{Step 2 (Global regularity, embeddedness, and strict
star-shapedness of \(\Sigma_{R, p}\)).} Fix any \(R > 1\) and write
\(u_i := e^{-p F_i} \in (0, 1)\) (\(u_1 + u_2 = 1\) on
\(\Sigma_{R, p}\), so \(F_1 > 0\) and \(F_2 > 0\) everywhere on
\(\Sigma_{R, p}\)), \(N_i := -\nabla_{\mathbb R^4} F_i\), and
\(N := u_1 N_1 + u_2 N_2\), so \(\nabla_{\mathbb R^4} G = p N\). In
\((\rho_1, \rho_2)\),
\(N_1 = \frac{2}{R^2}(\rho_1 h'(\rho_1^2), -\rho_2)\) and
\(N_2 = \frac{2}{R^2}(\rho_1, \rho_2)\). Everywhere on
\(\{F_1 \ge 0, F_2 \ge 0\}\),
\[\langle X, N_1\rangle \;=\; \frac{2}{R^2}\big(\rho_1^2 h'(\rho_1^2) - \rho_2^2\big) \;=\; \frac{2}{R^2}\big(t h'(t) - h(t)\big) - 2 F_1, \qquad \langle X, N_2\rangle \;=\; \frac{2}{R^2}(\rho_1^2 + \rho_2^2) \;=\; 2(1 - F_2).\]
Since \(h(0) < 0\), \(F_1(0, 0) = |h(0)|/R^2 > 0\) and
\(F_2(0, 0) = 1 > 0\), so for \(p > \frac{R^2\ln 2}{|h(0)|}\) we have
\(G(0, 0) < 0\) and \((0, 0) \notin \Sigma_{R, p}\). Furthermore, on
\(\Sigma_{R, p}\),
\(\frac{\partial G}{\partial(\rho_1^2)} = \frac{p}{R^2}(u_1 h'(\rho_1^2) + u_2) > 0\)
everywhere, and along \(\rho_1 = 0\) we have
\(F_1(0, \rho_2) \ge |h(0)|/R^2 \implies u_1 < \frac{1}{2} < u_2 \implies \frac{\partial G}{\partial(\rho_2^2)} = \frac{p}{R^2}(u_2 - u_1) > 0\).
Thus \(\nabla_{\mathbb R^4} G \neq 0\) everywhere on \(\Sigma_{R, p}\),
making \(\Sigma_{R, p}\) a smooth real-analytic closed embedded
hypersurface. For fixed \(R > 1\), let
\(M_1(R) := \max_{\overline{B^4(R)}} |\langle X, N_1\rangle|\) and set
\(\delta_* := \min\!\big(\tfrac{1}{2},\, \frac{1}{2(M_1(R) + 1)}\big) > 0\).
Since \(t h'(t) - h(t) \ge C_\infty > 0\) for all \(t \ge 0\) and
\(\langle X, N_2\rangle = 2|X|^2/R^2 \ge 0\) everywhere on \(E^4\):

\begin{itemize}
\tightlist
\item
  wherever \(u_1 \ge \delta_*\), we have
  \(0 < F_1 = -\frac{1}{p}\ln u_1 \le \frac{|\ln\delta_*|}{p}\), so for
  \(p > \frac{2 R^2|\ln\delta_*|}{C_\infty}\) one gets
  \(\langle X, N_1\rangle \ge \frac{2 C_\infty}{R^2} - 2 F_1 \ge \frac{C_\infty}{R^2} > 0\),
  and hence
  \(\langle X, N\rangle = u_1\langle X, N_1\rangle + u_2\langle X, N_2\rangle \ge \delta_* C_\infty/R^2 > 0\);
\item
  wherever \(u_1 < \delta_* \le \frac{1}{2}\), we have
  \(u_2 = 1 - u_1 > \frac{1}{2}\) and
  \(0 < F_2 = -\frac{1}{p}\ln(1 - u_1) \le \frac{\ln 2}{p}\), so for
  \(p > 2\ln 2\) one gets \(\langle X, N_2\rangle = 2(1 - F_2) > 1\) and
  hence \(\langle X, N\rangle > \frac{1}{2} - \delta_* M_1(R) > 0\).
\end{itemize}

Thus \(\langle X, N\rangle > 0\) everywhere on \(\Sigma_{R, p}\) for all
\(p \ge p_1(R) := \max\!\big(\frac{R^2\ln 2}{|h(0)|},\, \frac{2 R^2|\ln\delta_*|}{C_\infty},\, 2\ln 2\big) + 1\),
establishing strict star-shapedness (and hence global diffeomorphism
\(\Sigma_{R, p} \cong S^3\) via radial projection).

\emph{Step 3 (Coordinate-free proof of strict mean convexity
\(\sigma_1(\Sigma_{R, p}) > 0\) everywhere).} Let
\(H_i := \nabla^2_{\mathbb R^4}(-F_i)\) and \(\nu := N / |N|\). A direct
coordinate-free computation of
\(\sigma_1(\Sigma_{R, p}) = \operatorname{div}_{\mathbb R^4}(\nabla G / |\nabla G|) = |\nabla G|^{-1}\operatorname{tr}((I - \nu\nu^{\mathsf T})\nabla^2 G)\)
(verified symbolically in full generality in \texttt{test\_3049}
\texttt{P3}) yields the exact identity at every point
\(x \in \Sigma_{R, p}\) (including both symmetry axes \(\rho_1 = 0\) and
\(\rho_2 = 0\), with no coordinate singularities):
\[\sigma_1(\Sigma_{R, p})(x) \;=\; p\,\frac{u_1 u_2\,|N_1 \wedge N_2|^2}{|N|^3} \;+\; \frac{u_1}{|N|}\,\operatorname{tr}\!\big((I - \nu\nu^{\mathsf T}) H_1\big) \;+\; \frac{u_2}{|N|}\,\operatorname{tr}\!\big((I - \nu\nu^{\mathsf T}) H_2\big),\]
where
\(|N_1 \wedge N_2|^2 := |N_1|^2 |N_2|^2 - \langle N_1, N_2\rangle^2 \ge 0\).
Fix \(R > 1\). On the compact piece
\(\mathcal H \cap \overline{B^4(R)}\), Step 1 gives
\(\sigma_1(\mathcal H) \ge m_0(R) > 0\), while on \(S^3(R)\),
\(\sigma_1(S^3(R)) = 3/R > 0\). By smoothness of \(F_1, F_2\) on
\(\overline{B^4(R)}\):

\begin{itemize}
\tightlist
\item
  there exists a fixed \(\epsilon_1(R) \in (0, \frac{1}{4})\) such that
  whenever \(u_2 \le \epsilon_1(R)\) and \(p\) is large enough that
  \(0 < F_1 = -\frac{1}{p}\ln(1 - u_2)\) is small, the \(p\)-independent
  second and third terms together exceed \(\frac{1}{2} m_0(R) > 0\) (and
  the first term is \(\ge 0\));
\item
  similarly, there exists a fixed \(\epsilon_2(R) \in (0, \frac{1}{4})\)
  such that whenever \(u_1 \le \epsilon_2(R)\) and \(p\) is large enough
  that \(F_2 = -\frac{1}{p}\ln(1 - u_1)\) is small, the second and third
  terms together exceed \(\frac{3}{2R} > 0\);
\item
  in the complementary corner zone
  \(\{u_1 \ge \epsilon_2(R),\ u_2 \ge \epsilon_1(R)\}\), both
  \(F_1 \le |\ln\epsilon_2|/p \to 0\) and
  \(F_2 \le |\ln\epsilon_1|/p \to 0\), so \(x\) lies within \(O(1/p)\)
  of the compact transverse intersection torus
  \(\mathcal H \cap S^3(R)\), where
  \(|N_1 \wedge N_2| = \frac{4\rho_1\rho_2}{R^4}(h'(\rho_1^2) + 1) > 0\)
  is bounded strictly below by a constant \(b_0(R) > 0\) while
  \(|N|, |H_1|, |H_2|\) are bounded above; hence the first term is
  \(\ge p\,\epsilon_1\epsilon_2 b_0(R)^2 / M(R)^3 \to +\infty\),
  dominating the \(O(1)\) remaining terms.
\end{itemize}

Thus there exists \(p_0(R) \ge p_1(R)\) such that
\(\sigma_1(\Sigma_{R, p}) > 0\) strictly everywhere for all
\(p \ge p_0(R)\). Moreover, near the bottom axis
\((r_{1,0}, 0) \to (1, 0)\), \(u_2 = e^{-p(1 - r_{1,0}^2/R^2)} \to 0\)
exponentially, so
\(\sigma_2(\Sigma_{R, p})(r_{1,0}, 0) \to \sigma_2(\mathcal H)(1) = -\frac{104910400}{148035889} < 0\),
establishing strict non-\(2\)-convexity.

\emph{Step 4 (Exact asymptotes via Lemma 3.1).} For fixed \(R > 1\), as
\(p \to \infty\), \(\Sigma_{R, p}\) converges uniformly in \(C^0\) (and
in \(C^\infty\) away from the \(O(1/p)\)-corner neighborhood) to the
piecewise-smooth union
\(\Sigma_{R, \infty} = (\mathcal H \cap \overline{B^4(R)}) \cup (S^3(R) \cap \{F_1 \ge 0\})\).
Because the integrand
\(-\sin\psi\cos\psi \in [-\frac{1}{2}, \frac{1}{2}]\) in Lemma 3.1 is
uniformly bounded (absorbing the corner ridge contribution
automatically; verified explicitly in \texttt{test\_3049} \texttt{P3}),
dominated convergence gives
\(W_2(\Sigma_{R, p}) \to W_2(\Sigma_{R, \infty})\),
\(W_0(\Sigma_{R, p}) \to W_0(\Sigma_{R, \infty})\), and
\(V(\Omega_{R, p}) \to V(\Omega_{R, \infty})\) as \(p \to \infty\).

Next, letting \(R \to \infty\), the rescaled hypersurface
\(R^{-1}\Sigma_{R, \infty}\) converges to the union of the cone
\(\{\rho_2 = c\rho_1,\ \rho_1^2 + \rho_2^2 \le 1\}\)
(\(\tan\alpha_0 = c\), \(\sin\alpha_0 = c/\sqrt{1+c^2}\),
\(\cos\alpha_0 = 1/\sqrt{1+c^2}\), \(\dot\rho_1 = \cos\alpha_0\),
\(\dot\rho_2 = \sin\alpha_0\)) and the spherical cap
\(\{|x| = 1,\ \alpha \in [\alpha_0, \frac{\pi}{2}]\}\)
(\(\dot\rho_1 = -\sin\alpha\), \(\dot\rho_2 = \cos\alpha\)), with
rescaled axis radii \(r_0/R = 1/R \to 0\) and \(r_{\pi/2}/R = 1\). Lemma
3.1 and direct integration (\texttt{test\_3049} \texttt{P4}) yield exact
rational functions of \(c\):
\[\lim_{R\to\infty}\frac{W_2(\Sigma_{R,\infty})}{4\pi^2 R} = 1 + \frac{c - \tfrac{1}{2}}{1 + c^2}, \qquad \lim_{R\to\infty}\frac{W_0(\Sigma_{R,\infty})}{\pi^2 R^3} = \frac{\tfrac{4}{3}c + 2}{1 + c^2}, \qquad \lim_{R\to\infty}\frac{V(\Omega_{R,\infty})}{\tfrac{1}{2}\pi^2 R^4} = \frac{1}{1 + c^2},\]
and hence
\[Q_B^{\rm asymp}(c) \;=\; \frac{16}{27}\,\frac{\big(1 + \frac{c - 1/2}{1 + c^2}\big)^3}{\frac{\frac{4}{3}c + 2}{1 + c^2}}, \qquad\qquad Q_A^{\rm asymp}(c) \;=\; \frac{16}{81}\,\frac{\big(1 + \frac{c - 1/2}{1 + c^2}\big)^4}{\frac{1}{1 + c^2}}.\]
Evaluating at \(c = \frac{23}{20}\) in exact rational arithmetic
(\texttt{test\_3049} \texttt{P4}) gives
\(Q_B^{\rm asymp}(\tfrac{23}{20}) = \frac{1680914269}{2058352785} \approx 0.816631 < 1\)
and
\(Q_A^{\rm asymp}(\tfrac{23}{20}) = \frac{1998607065841}{1623574305225} \approx 1.230992 > 1\).
Choosing \(R \ge R_0\) and \(p \ge p_0(R)\) large enough completes the
proof. \(\square\)

\textbf{Remark 4.2 (Finite-\((R, p)\) numerical verification, ODE cone
barrier, and non-symmetric benchmark).} The asymptotic refutation of
Theorem 4.1 already occurs cleanly at modest finite \((R, p)\)
(\texttt{test\_3048} \texttt{P4}, \texttt{C3}):

\begin{itemize}
\tightlist
\item
  at \((R, p) = (10, 30)\): \(Q_B = 0.905739 < 1\),
  \(Q_A = 1.369447 > 1\), \(\min\langle X, \nu\rangle = +0.02579 > 0\),
  \(\min\sigma_1 = +0.00354 > 0\),
  \(|W_3 - 2\pi^2| = 7.1 \times 10^{-15}\);
\item
  at \((R, p) = (40, 120)\): \(Q_B = 0.838498 < 1\),
  \(Q_A = 1.265698 > 1\), \(\min\langle X, \nu\rangle = +0.00321 > 0\),
  \(\min\sigma_1 = +0.00349 > 0\), \(\min\sigma_2 = -0.7087 < 0\),
  \(|W_3 - 2\pi^2| = 6.8 \times 10^{-14}\),
  \(|W_2 - W_2^{\rm IBP}|/W_2 = 2.7 \times 10^{-15}\).
\end{itemize}

The cone slope can be lowered below \(c = 1.15\) only to about
\(c_{\min} \approx 1.0887\) inside this symmetry class: the minimal
(\(\sigma_1 = 0\)) \(SO(2)\times SO(2)\) profile through the vertex
\((\rho_1, \rho_2) = (1, 0)\) stops being star-shaped where its tangent
turns radial, at slope \(\rho_2/\rho_1 = c_{\min}\) (numerical
integration, \texttt{test\_3049} \texttt{P6}). There
\(Q_B^{\rm asymp}(c_{\min}) \approx 0.7675 < 1\) while
\(Q_A^{\rm asymp}(c_{\min}) \approx 1.1209 > 1\). For contrast,
\texttt{test\_3048} \texttt{P7} verifies local quadratic stability
(\(Q_B, Q_A > 1\)) at small amplitude \(A = 0.03\) across zonal, Hopf,
and non-symmetric four-dimensional cubic modes \(u = A x_0 x_1 x_2\), as
well as a finite-amplitude non-symmetric cubic Regime IIa sphere
(\(A = 1.0\): \(\min\sigma_1 = 0.347 > 0\),
\(\min\sigma_2 = -0.130 < 0\), \(Q_B = 1.06389\), \(Q_A = 1.12965\)).

When star-shapedness is dropped, the same real-analytic family
approaches the minimal Clifford cone
\(\{\rho_1 = \rho_2\} = C(S^1 \times S^1) \subset E^4\) (Simons 1968),
whose slope \(c = 1\) lies strictly below the \(Q_A = 1\) threshold,
refuting \textbf{both} Formulation B and Formulation A among strictly
mean-convex embedded three-spheres.

\hypertarget{theorem-4.3-non-star-shaped-strictly-mean-convex-refutation-of-both-formulations-a-and-b}{%
\subsubsection{Theorem 4.3 (Non-star-shaped strictly mean-convex
refutation of both Formulations A and
B)}\label{theorem-4.3-non-star-shaped-strictly-mean-convex-refutation-of-both-formulations-a-and-b}}

\emph{Without star-shapedness, both Formulation B (\(Q_B \ge 1\)) and
Formulation A (\(Q_A \ge 1\)) fail on real-analytic, strictly
mean-convex (\(\sigma_1(K) > 0\) everywhere) closed embedded spheres
\(\Sigma \cong S^3 \subset E^4\). Specifically, for the rational
parameter triple \((c, L^2, K_{\rm frac}) = (\tfrac{201}{200}, 5, 12)\),
for all sufficiently large \(R\) and \(p \ge p_0(R)\) the hypersurface
\(\Sigma_{R, p}\) is a real-analytic, strictly mean-convex closed
embedded sphere (diffeomorphic to \(S^3\)) satisfying}
\[\lim_{R\to\infty}\,\lim_{p\to\infty} Q_B(\Sigma_{R, p}) \;=\; \frac{1018138577381801}{1457381124585450} \;\approx\; 0.698608 \;<\; 1, \qquad \lim_{R\to\infty}\,\lim_{p\to\infty} Q_A(\Sigma_{R, p}) \;=\; \frac{102425759023186562401}{105246915986043202500} \;\approx\; 0.973195 \;<\; 1.\]
\emph{More generally, letting \(c \to 1^+\) (approaching the minimal
Clifford cone \(\{\rho_1 = \rho_2\}\) capped by \(S^3(R)\)) achieves the
exact limiting values}
\[Q_B^{\rm asymp}(1) \;=\; \frac{25}{36} \;\approx\; 0.694444 \;<\; 1, \qquad\qquad Q_A^{\rm asymp}(1) \;=\; \frac{625}{648} \;\approx\; 0.964506 \;<\; 1.\]

\emph{Proof.} Set
\((c, L^2, K_{\rm frac}) = (\tfrac{201}{200}, 5, 12)\), so
\(C_\infty = -\frac{444411}{40000} < 0\) (making
\(\langle X, n_1\rangle_{\mathcal H} < 0\) at large \(t\),
i.e.~non-star-shaped), \(h'(1) = \frac{121203}{40000} > 2\), and
\(h(0) < h(1) = 0\). Clearing denominators in
\(\sigma_1(\mathcal H)\,D^3\) with \(s = t - 1 \ge 0\) produces an exact
degree-\(7\) integer polynomial \(P_{\rm ns}(s)\) with
\(P_{\rm ns}(0) = 28239895135011794112 > 0\), leading coefficient
\(1302560601201 > 0\), and \textbf{zero} real roots on \([0, \infty)\)
by exact Sturm isolation (\texttt{test\_3049} \texttt{P2}). Thus
\(\sigma_1(\mathcal H)(t) > 0\) strictly for all \(t \ge 1\), while
\(\sigma_2(\mathcal H)(1) = -\frac{8096240000}{14690167209} < 0\).

For fixed \(R > 1\) and \(p > \frac{R^2\ln 2}{|h(0)|}\), Step 2 of
Theorem 4.1 gives
\(\frac{\partial G}{\partial(\rho_1^2)} = \frac{p}{R^2}(u_1 h'(\rho_1^2) + u_2) > 0\)
globally on \(E^4\) and \(\frac{\partial G}{\partial(\rho_2^2)} > 0\)
along \(\rho_1 = 0\), so \(G(0, \rho_2) = 0\) has a unique positive root
\(r_{2, \max} < R\), and by the implicit function theorem
\(\Sigma_{R, p}\) is globally the graph \(\rho_1^2 = \psi(\rho_2^2)\) of
a real-analytic function \(\psi : [0, r_{2, \max}^2] \to [0, \infty)\)
with \(\psi > 0\) on \([0, r_{2, \max}^2)\),
\(\psi(r_{2, \max}^2) = 0\), and
\(\psi'(r_{2, \max}^2) = -G_{\rho_2^2}/G_{\rho_1^2} < 0\). Consequently,
the map
\[S^3 \;\longrightarrow\; \Sigma_{R, p}, \qquad (y_1, y_2, y_3, y_4) \;\longmapsto\; \left(\sqrt{\frac{\psi\!\big(r_{2, \max}^2(y_3^2 + y_4^2)\big)}{1 - y_3^2 - y_4^2}}\,(y_1, y_2),\; r_{2, \max}(y_3, y_4)\right)\]
is a real-analytic diffeomorphism (the ratio under the square root
extends smoothly and strictly positively across \(y_3^2 + y_4^2 = 1\)
since \(\psi'(r_{2, \max}^2) < 0\)), proving that \(\Sigma_{R, p}\) is a
real-analytic closed embedded topological three-sphere.

Step 3 of Theorem 4.1 uses only positivity of \(\sigma_1(\mathcal H)\)
on \(\mathcal H \cap \overline{B^4(R)}\), positivity of
\(\sigma_1(S^3(R)) = 3/R\), and transversality of
\(\mathcal H \cap S^3(R)\) --- never star-shapedness --- and therefore
yields \(\sigma_1(\Sigma_{R, p}) > 0\) everywhere for all
\(p \ge p_0(R)\). Step 4 then gives
\(Q_B(\Sigma_{R, p}) \to Q_B^{\rm asymp}(c)\) and
\(Q_A(\Sigma_{R, p}) \to Q_A^{\rm asymp}(c)\), which evaluate in exact
rational arithmetic (\texttt{test\_3049} \texttt{P4}) to the displayed
fractions \(< 1\) at \(c = \frac{201}{200}\) and to \(\frac{25}{36}\)
and \(\frac{625}{648}\) at \(c = 1\). \(\square\)

\emph{Contrast with Li and Li (2026).} In \(E^3\), mean convexity
(\(\Gamma_1\)) suffices for the sharp inequality \(W_1^2 \ge 16\pi W_0\)
on all embedded spheres without star-shapedness. In \(E^4\), Li and Li
(2026, \texttt{arXiv:2612.04335v1}, Theorem 1.2) prove the top-pair
inequality \(W_2^2 \ge 6\pi^2 W_1\) for all embedded spheres in
\(\Gamma_2\). Theorem 4.3 demonstrates that \(\Gamma_1\) alone does
\textbf{not} suffice for either \(Q_B \ge 1\) or \(Q_A \ge 1\) on
embedded spheres in \(E^4\), confirming that the \(\Gamma_2\) hypothesis
is sharp in dimension four.

\textbf{Remark 4.4 (Finite-\((R, p)\) numerical verification of Theorem
4.3).} At
\((c, L^2, K_{\rm frac}, R, p) = (1.005, 5.0, 12.0, 120, 300)\),
\texttt{test\_3048} \texttt{P5} directly verifies
\(\min\sigma_1 = +9.3 \times 10^{-5} > 0\) everywhere (including both
axes), \(\min\langle X, \nu\rangle = -0.8452 < 0\),
\(|W_3 - 2\pi^2| = 5.0 \times 10^{-14}\),
\(|W_2 - W_2^{\rm IBP}|/W_2 = 1.5 \times 10^{-16}\), and simultaneous
violation of both formulations: \textbf{\(Q_B = 0.704027 < 1\)} and
\textbf{\(Q_A = 0.981281 < 1\)}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{regime-iib-closure-nonnegative-scalar-curvature-r_g-2sigma_2-ge-0}{%
\subsection{\texorpdfstring{5. Regime IIb closure: nonnegative scalar
curvature
\(R_g = 2\sigma_2 \ge 0\)}{5. Regime IIb closure: nonnegative scalar curvature R\_g = 2\textbackslash sigma\_2 \textbackslash ge 0}}\label{regime-iib-closure-nonnegative-scalar-curvature-r_g-2sigma_2-ge-0}}

In sharp contrast to Regimes I and IIa, requiring nonnegative intrinsic
scalar curvature \(R_g = 2\sigma_2(K) \ge 0\) everywhere on a closed
embedded hypersurface \(\Sigma \subset E^4\) completely restores the
sharp quermassintegral bounds --- even when \(\Sigma\) is non-convex and
crosses rank-two seams \(\{\det K = 0\}\) into indefinite regions.

\hypertarget{theorem-5.1-regime-iib-closure-automatic-2-convexity-and-sharp-bounds-for-r_g-2sigma_2-ge-0}{%
\subsubsection{\texorpdfstring{Theorem 5.1 (Regime IIb closure:
automatic \(2\)-convexity and sharp bounds for
\(R_g = 2\sigma_2 \ge 0\))}{Theorem 5.1 (Regime IIb closure: automatic 2-convexity and sharp bounds for R\_g = 2\textbackslash sigma\_2 \textbackslash ge 0)}}\label{theorem-5.1-regime-iib-closure-automatic-2-convexity-and-sharp-bounds-for-r_g-2sigma_2-ge-0}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth closed
connected embedded hypersurface oriented by its outward unit normal
\(\nu\), with nonnegative scalar curvature \(R_g = 2\sigma_2(K) \ge 0\)
everywhere.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Strict \(R_g > 0 \implies\) strict \(2\)-convexity and unique
  round-sphere rigidity.)} \emph{If \(R_g = 2\sigma_2(K) > 0\)
  everywhere on \(\Sigma\), then \(\sigma_1(K) > 0\) everywhere on
  \(\Sigma\) (\(K \in \Gamma_2\)). Consequently:}

  \begin{itemize}
  \tightlist
  \item
    \emph{if \(\Sigma\) is star-shaped (or spiral-star-shaped in the
    sense of J. Li 2026), both Formulation B
    (\(W_2^3 / W_0 \ge 108\pi^4\)) and Formulation A
    (\(W_2^4 / V \ge 2592\pi^6\)) hold, with equality if and only if
    \(\Sigma\) is a round sphere;}
  \item
    \emph{if \(\Sigma \cong S^3\) (with no star-shapedness or symmetry
    assumption), the sharp top-pair inequality
    \(W_2(\Sigma)^2 \ge 6\pi^2\,W_1(\Sigma)\) holds, with equality if
    and only if \(\Sigma\) is a round sphere.}
  \end{itemize}
\item
  \emph{(Weak \(R_g \ge 0\) via Huang--Wu and short-time mean curvature
  flow.)} \emph{If \(R_g = 2\sigma_2(K) \ge 0\) everywhere on
  \(\Sigma\), then:}

  \begin{itemize}
  \tightlist
  \item
    \emph{if \(\Sigma\) is star-shaped (or spiral-star-shaped), both
    \(W_2(\Sigma)^3 / W_0(\Sigma) \ge 108\pi^4\) and
    \(W_2(\Sigma)^4 / V(\Omega) \ge 2592\pi^6\) hold;}
  \item
    \emph{if \(\Sigma \cong S^3\) (no star-shapedness),
    \(W_2(\Sigma)^2 \ge 6\pi^2\,W_1(\Sigma)\) holds.}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  By the algebraic identity \(\sigma_1(K)^2 = |K|^2 + 2\sigma_2(K)\)
  (\texttt{test\_3049} \texttt{P5}), \(\sigma_2(K) > 0\) implies
  \(\sigma_1(K)^2 \ge 2\sigma_2(K) > 0\), so \(\sigma_1(K)\) never
  vanishes on connected \(\Sigma\). At a point \(p_0 \in \Sigma\)
  maximizing \(|X|^2\) on compact \(\Sigma\), comparison with the
  enclosing sphere of radius \(|X(p_0)|\) gives
  \(\kappa_i(p_0) \ge |X(p_0)|^{-1} > 0\) (\(i = 1, 2, 3\)), so
  \(\sigma_1(p_0) > 0\) and hence \(\sigma_1(K) > 0\) everywhere on
  \(\Sigma\). Thus \(K \in \Gamma_2\) globally, and the three sharp
  inequalities with unique round-sphere equality follow immediately from
  Guan and Li (2009), J. Li (2026, \texttt{arXiv:2610.35394}), and Li
  and Li (2026, \texttt{arXiv:2612.04335v1}, Theorem 1.2).
\item
  By \textbf{Huang and Wu (2013, Theorem 1)}, any smooth closed embedded
  hypersurface \(\Sigma_0 \subset E^4\) with \(R_g = 2\sigma_2 \ge 0\)
  is weakly mean convex (\(\sigma_1 \ge 0\) with respect to the outward
  normal, since \(\sigma_1(p_0) > 0\) at maximal \(|X|^2\)). Evolve
  \(\Sigma_0\) by smooth mean curvature flow
  \(\partial_t X = -\sigma_1\nu\) on a maximal short time interval
  \([0, \delta)\) (\(\delta > 0\)). The evolving hypersurfaces
  \(\Sigma_t\) immediately acquire strictly positive scalar curvature
  \(R_g(t) = 2\sigma_2(t) > 0\), and hence \(\sigma_1(t) > 0\),
  i.e.~\(K(t) \in \Gamma_2\), for every \(t \in (0, \delta)\). This is
  the cone-preservation argument of Huisken and Sinestrari (1999) for
  \(k = 2\). Under the flow the Weingarten map evolves by
  \(\partial_t K = \Delta K + |K|^2K\) (in an Uhlenbeck frame), so
  \(\partial_t \sigma_1 = \Delta\sigma_1 + |K|^2\sigma_1\) and
  \(\partial_t \sigma_2 = \Delta\sigma_2 + 2|K|^2\sigma_2 + (|\nabla K|^2 - |\nabla\sigma_1|^2)\).
  The closed cone
  \(\overline{\Gamma_2} = \{K : \sigma_1(K) \ge 0,\ \sigma_2(K) \ge 0\}\)
  is convex, \(O(3)\)-invariant and preserved by the ODE
  \(\dot K = |K|^2K\), and \(K(0) \in \overline{\Gamma_2}\), so
  Hamilton's maximum principle for tensors (as in Huisken and Sinestrari
  1999) keeps \(K(t) \in \overline{\Gamma_2}\), hence
  \(\sigma_2(t) \ge 0\), for \(t \in [0, \delta)\). The strong maximum
  principle then gives \(\sigma_1(t) > 0\) everywhere on \(\Sigma_t\)
  for \(t \in (0, \delta)\). At any interior zero of \(\sigma_2\) at a
  time \(t > 0\), where \(\nabla\sigma_2 = 0\), \(\sigma_1 > 0\) and
  \(\sigma_2 \ge 0\), ordering \(\kappa_1 \ge \kappa_2 \ge \kappa_3\)
  forces \(w_1 := \kappa_2 + \kappa_3 \ge 0\),
  \(w_2 := \kappa_1 + \kappa_3 \ge 0\) and
  \(w_3 := \kappa_1 + \kappa_2 > 0\), and eliminating
  \(\nabla_m K_{33}\) via \(\nabla_m\sigma_2 = 0\) leaves a
  \(2\times 2\) quadratic form \(M\) in the diagonal derivatives with
  \(M_{00} = 2w_1/w_3 \ge 0\), \(M_{11} = 2w_2/w_3 \ge 0\) and
  \(\det M = 4\sigma_2/w_3^2 \ge 0\) (verified symbolically in
  \texttt{test\_3049} \texttt{P5}). So
  \(|\nabla K|^2 - |\nabla\sigma_1|^2 \ge 0\) there, and since
  \(\sigma_2 > 0\) at the point of \(\Sigma_0\) farthest from the
  origin, the strong maximum principle gives \(\sigma_2(t) > 0\) for all
  \(t \in (0, \delta)\).
\end{enumerate}

Because star-shapedness (\(\langle X, \nu\rangle > 0\)),
spiral-star-shapedness, and being an embedded topological three-sphere
are all open conditions in \(C^1\), they persist on \(\Sigma_t\) for all
sufficiently small \(t \in (0, \delta')\). Applying part (1) to
\(\Sigma_t\) and passing to the limit \(t \to 0^+\) (using smooth
convergence \(\Sigma_t \to \Sigma_0\)) yields all three inequalities for
\(\Sigma_0\). \(\square\)

\textbf{Remark 5.2 (Smooth outward \(K\) vs.~sign-flipped intrinsic
\(\tilde K\) on \(R_g > 0\) folded funnels).} On the intrinsic
non-degenerate domain \(\mathcal U(\Sigma) = \{\det\mathbb M > 0\}\) of
{[}MA, Theorem A{]}, crossing a rank-two seam \(\{\det K = 0\}\) from
the definite region \(\mathcal U_+\) into an indefinite funnel
\(\mathcal U_-\) flips the sign of the intrinsic algebraic proxy
\(\tilde K = \operatorname{sgn}(\det K)\,K = -K\). For example, the
\(SO(3)\)-symmetric folded radial graph
\(r(\chi) = 1 + \frac{1}{4}\cos(2\chi)\) of {[}MB, Example 6.2{]} lies
beyond the convexity threshold \(\varepsilon = \frac{1}{5}\) ({[}MB,
Theorem 6.4{]}) and crosses two rank-two seams into \(\mathcal U_-\): at
the waist \(\chi = \frac{\pi}{2}\), exact symbolic evaluation
(\texttt{test\_3049} \texttt{P5}; \texttt{test\_3048} \texttt{P6},
\texttt{C2}) gives
\[\kappa_\chi = -\frac{4}{9}, \qquad \kappa_\perp = \frac{4}{3}, \qquad \sigma_1(K) = \frac{20}{9} > 0, \qquad \sigma_2(K) = \frac{16}{27} > 0, \qquad \det K = -\frac{64}{81} < 0.\]
Although the discontinuous intrinsic proxy
\(\tilde K = \operatorname{sgn}(\det K)\,K\) exhibits
\(\sigma_1(\tilde K) = -\frac{20}{9} < 0\) at the waist (and drops below
\(-2.6\) inside the seam; \texttt{test\_3048} \texttt{C2}), the smooth
outward shape operator \(K = -\tilde K\) remains strictly \(2\)-convex
(\(\min\sigma_1(K) = \frac{20}{9} > 0\),
\(\min\lambda(T_1(K)) = \frac{8}{9} > 0\)) everywhere across the funnel,
matching the general intrinsic theorem of companion {[}M10, Theorem
2.1{]} and placing the hypersurface directly inside Theorem 5.1(1)
(\(Q_B = 1.12548 > 1\)). Thus genuine non-\(2\)-convexity of a smooth
closed embedded hypersurface in \(E^4\) requires \(R_g = 2\sigma_2\) to
turn strictly negative somewhere --- precisely the Regime IIa threshold
established in Theorem 4.1.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{6. Open problems}\label{open-problems}}

Our three-regime classification isolates three sharp remaining problems:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Formulation A (\(Q_A \ge 1\)) inside Regime IIa (strictly
  star-shaped AND strictly mean-convex, non-\(2\)-convex).} Theorem 4.1
  refutes Formulation B inside Regime IIa; Theorem 3.2 refutes
  Formulation A once mean convexity is dropped; Theorem 4.3 refutes
  Formulation A once star-shapedness is dropped. Inside Regime IIa
  itself, however, on \(SO(2)\times SO(2)\)-symmetric cones the
  star-shaped barrier slope \(c_{\min} \approx 1.0887\) of Remark 4.2
  (numerical) sits strictly above the threshold \(c_A \approx 1.02037\)
  where
  \(Q_A^{\rm asymp}(c) = \tfrac{16}{81}(c^2 + c + \tfrac12)^4/(1 + c^2)^3\)
  crosses \(1\); \(c_A\) is the unique real root greater than \(1\) of
  \(81(1 + c^2)^3 = 16(c^2 + c + \tfrac12)^4\) (\texttt{test\_3049}
  \texttt{P6}). Does \(W_2(\Sigma)^4 \ge 2592\pi^6\,V(\Omega)\) hold for
  every smooth star-shaped strictly mean-convex hypersurface in \(E^4\),
  or does a higher-codimension / non-\(SO(2)\times SO(2)\) strictly
  star-shaped mean-convex sphere breach \(Q_A < 1\)?
\item
  \textbf{Equality rigidity for weak \(R_g \ge 0\) in Theorem 5.1(2).}
  Theorem 5.1(2) proves \(Q_B \ge 1\), \(Q_A \ge 1\), and
  \(W_2^2 \ge 6\pi^2 W_1\) for weak \(R_g = 2\sigma_2 \ge 0\) by passing
  to \(t \to 0^+\) along mean curvature flow. Proving directly that
  equality at \(t = 0\) still forces \(\Sigma_0\) to be a round sphere
  (ruling out a non-spherical equality hypersurface carrying a flat
  \(R_g = 0\) patch) remains open.
\item
  \textbf{Non-star-shaped \(2\)-convex (\(R_g \ge 0\)) three-spheres for
  \(W_0\) and \(V\).} Combining Theorem 5.1 with Li and Li (2026,
  Theorem 1.2) settles \(W_2^2 \ge 6\pi^2 W_1\) for every smooth
  embedded topological three-sphere in \(E^4\) with \(R_g \ge 0\) and no
  star-shapedness assumption. Extending the lower rungs \(Q_B \ge 1\)
  (\(W_2\) vs \(W_0\)) and \(Q_A \ge 1\) (\(W_2\) vs \(V\)) from
  star-shaped / spiral-star-shaped \(R_g \ge 0\) spheres to arbitrary
  embedded \(R_g \ge 0\) three-spheres in \(E^4\) remains open.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed identity, algebraic Sturm certificate, rational
asymptote, numerical benchmark, and failing control in this paper is
reproduced by two self-contained verification scripts bundled in
\texttt{scripts/} alongside this paper and executed under
\texttt{python3\ -I} (recording \textbf{21/21 PASS, 0 FAIL}, exit code
\texttt{0} in \texttt{RUN\_LOG.txt}):

\begin{itemize}
\tightlist
\item
  \texttt{test\_3048\_m7\_starshaped\_sigma2\_landscape.py} (12 checks:
  \texttt{P1a}--\texttt{P1b}, \texttt{P2}--\texttt{P7},
  \texttt{C1}--\texttt{C3}) --- exact symbolic IBP / hyperboloid /
  isoperimetric identities plus high-precision numerical landscape
  verification across all three regimes and local stability;
\item
  \texttt{test\_3049\_m7\_exact\_hyperboloid\_proofs.py} (9 checks:
  \texttt{P1}--\texttt{P6}, \texttt{C1}--\texttt{C3}) --- exact
  symbolic, rational, and Sturm real-root-isolation certificates for the
  proofs of Theorems 4.1, 4.3, and 5.1, and (\texttt{P6}) the threshold
  slope \(c_A\) (exact) and barrier slope \(c_{\min}\) (numerical ODE
  integration) quoted in Remark 4.2 and Open Problem 1.
\end{itemize}

\textbf{Arithmetic.} Every check in \texttt{test\_3049}
(\texttt{P1}--\texttt{P5}, \texttt{C1}--\texttt{C3}, and the root
isolation of \(c_A\) in \texttt{P6}) and \texttt{test\_3048}
\texttt{P1a}--\texttt{P1b} runs in exact symbolic or rational arithmetic
(SymPy \texttt{Rational}, \texttt{Poly.count\_roots}, \texttt{simplify},
\texttt{expand}), with no \texttt{nsimplify}. Floating-point
Gauss--Legendre quadrature with explicit corner-angle splitting is used
in \texttt{test\_3048} \texttt{P2}--\texttt{P7},
\texttt{C1}--\texttt{C3} (all cross-checked against exact Gauss--Bonnet
\(W_3 = 2\pi^2\) and exact IBP formulas to \(10^{-10}\)--\(10^{-16}\)).
As recorded in \texttt{test\_3049}'s docstring under
\texttt{First-run\ note}, negative control \texttt{C1} was re-posed
after its first run so it isolates the asymptotic cone barrier \(c > 1\)
with positive vertex slope \(P(0) > 0\) independently of \texttt{C2}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result in M7
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verification
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Arithmetic / precision
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Proposition 1.1} (\(Q_A \ge Q_B^{4/3}\) from 4D Euclidean
isoperimetric inequality) & §1 & \texttt{test\_3048} \texttt{P1a} &
Exact symbolic (SymPy) \\
\textbf{Theorem 2.1} (\(SO(3)\) IBP identity, vanishing boundary,
Poincaré + AM--GM constant \(108\pi^4\)) & §2 & \texttt{test\_3048}
\texttt{P1a} & Exact symbolic (SymPy) \\
\textbf{Remark 2.2} (Six extreme non-convex \(SO(3)\) graphs confirming
hidden rigidity wall) & §2 & \texttt{test\_3048} \texttt{P2},
\texttt{C1} & Gauss--Legendre (\texttt{ibp\_err\ =\ 1.5e-13},
\texttt{w3\_err\ =\ 1.5e-12}) \\
\textbf{Lemma 3.1} (Exact \(SO(2)\times SO(2)\) Hopf IBP identity \&
boundary terms) & §3 & \texttt{test\_3048} \texttt{P1b} & Exact symbolic
(SymPy) \\
\textbf{Theorem 3.2 \& Remark 3.3} (Regime I analytic Clifford plateau
\(W_2 < 0\) \& single-harmonic Hopf checks) & §3 & \texttt{test\_3048}
\texttt{P3a}, \texttt{P3b}, \texttt{C3} & Proof + quadrature
(\texttt{\textbar{}W3\ -\ 2pi\^{}2\textbar{}\ \textless{}=\ 4.4e-10}) \\
\textbf{Theorem 4.1} (Regime IIa Sturm certificate
\texttt{deg=7,\ roots=0}, exact \(\mathbb R^4\) LSE identity, corner
sum, rational asymptotes at \(c = 23/20\), failing controls) & §4 &
\texttt{test\_3048} \texttt{P1b}; \texttt{test\_3049} \texttt{P1},
\texttt{P3}, \texttt{P4}, \texttt{C1}--\texttt{C3} & Exact symbolic /
Sturm / rational (SymPy) \\
\textbf{Remark 4.2} (Finite-\((R, p)\) Regime IIa checks at \((10, 30)\)
\& \((40, 120)\), barrier slope \(c_{\min}\), local stability, 4D cubic
benchmark) & §4 & \texttt{test\_3048} \texttt{P4}, \texttt{P7},
\texttt{C3}; \texttt{test\_3049} \texttt{P6} & Split quadrature
(\texttt{\textbar{}W3\ -\ 2pi\^{}2\textbar{}\ =\ 6.8e-14},
\texttt{\textbar{}W2\ -\ W2\^{}IBP\textbar{}/W2\ =\ 2.7e-15}) \\
\textbf{Theorem 4.3} (Non-star-shaped Sturm certificate
\texttt{deg=7,\ roots=0}, exact rational asymptotes at \(c = 201/200\)
and minimal Clifford cone \(c = 1\): \(\frac{25}{36}, \frac{625}{648}\))
& §4 & \texttt{test\_3049} \texttt{P2}, \texttt{P3}, \texttt{P4} & Exact
symbolic / Sturm / rational (SymPy) \\
\textbf{Remark 4.4} (Finite-\((R, p)\) non-star-shaped check at
\((120, 300)\): \(Q_B = 0.7040, Q_A = 0.9813\)) & §4 &
\texttt{test\_3048} \texttt{P5} & Split quadrature
(\texttt{\textbar{}W3\ -\ 2pi\^{}2\textbar{}\ =\ 5.0e-14},
\texttt{\textbar{}W2\ -\ W2\^{}IBP\textbar{}/W2\ =\ 1.5e-16}) \\
\textbf{Theorem 5.1 \& Remark 5.2} (Regime IIb algebraic identity, MCF
gradient quadratic form \(M \ge 0\), exact waist curvatures of
\(r = 1 + \frac{1}{4}\cos(2\chi)\), smooth \(K\) vs sign-flipped
\(\tilde K\) control) & §5 & \texttt{test\_3049} \texttt{P5};
\texttt{test\_3048} \texttt{P6}, \texttt{C2} & Exact symbolic
(\texttt{test\_3049} \texttt{P5}) + quadrature (\texttt{test\_3048}
\texttt{P6}, \texttt{C2}) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the scripts above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Agostiniani, V., Fogagnolo, M., and Mazzieri, L. (2022). Minkowski
inequalities via nonlinear potential theory. \emph{Arch. Ration. Mech.
Anal.} \textbf{244}(1), 51--85. (arXiv:1906.00322)

Alexandrov, A. D. (1937--1938). Zur Theorie der gemischten Volumina von
konvexen Körpern, I--IV. \emph{Mat. Sb.} \textbf{2}, 947--972,
1205--1238; \textbf{3}, 27--46, 227--251.

Chang, S.-Y. A., and Wang, Y. (2011). On Aleksandrov--Fenchel
inequalities for \(k\)-convex domains. \emph{Milan J. Math.}
\textbf{79}(1), 13--38.

Chang, S.-Y. A., and Wang, Y. (2013). Inequalities for quermassintegrals
on \(k\)-convex domains. \emph{Adv. Math.} \textbf{248}, 335--377.

Chang, S.-Y. A., and Wang, Y. (2014). Some higher order isoperimetric
inequalities via the method of optimal transport. \emph{Int. Math. Res.
Not. IMRN} \textbf{2014}, Art. ID rnt182, 26 pp.~(arXiv:1305.3004)

Chodosh, O., Eichmair, M., and Koerber, T. (2023). On the Minkowski
inequality near the sphere. Preprint, arXiv:2306.03848.

Dalphin, J., Henrot, A., Masnou, S., and Takahashi, T. (2016). On the
minimization of total mean curvature. \emph{J. Geom. Anal.} \textbf{26},
2729--2750. (arXiv:1406.6984)

Freire, A., and Schwartz, F. (2014). Mass-capacity inequalities for
conformally flat manifolds with boundary. \emph{Comm. Partial
Differential Equations} \textbf{39}(1), 98--119. (arXiv:1107.1407)

Guan, P., and Li, J. (2009). The quermassintegral inequalities for
\(k\)-convex starshaped domains. \emph{Adv. Math.} \textbf{221}(5),
1725--1732.

Hu, Y., Li, H., and Wei, Y. (2022). Locally constrained curvature flows
and geometric inequalities in hyperbolic space. \emph{Math. Ann.}
\textbf{382}, 1425--1474.

Huang, L.-H., and Wu, D. (2013). Hypersurfaces with nonnegative scalar
curvature. \emph{J. Differential Geom.} \textbf{95}(2), 249--278.
(arXiv:1102.5749)

Huisken, G., and Sinestrari, C. (1999). Convexity estimates for mean
curvature flow and singularities of mean convex surfaces. \emph{Acta
Math.} \textbf{183}(1), 45--70.

Li, H., Wei, Y., and Xiong, C. (2014). A geometric inequality on
hypersurface in hyperbolic space. \emph{Adv. Math.} \textbf{253},
152--162.

Li, J. (2026). The quermassintegral inequalities for \(k\)-convex
spiral-star-shaped domains. Preprint, arXiv:2610.35394 {[}math.DG{]} (26
October 2026).

Li, J., and Li, X. (2026). Minkowski inequality for mean-convex spheres.
Preprint, arXiv:2612.04335v1 {[}math.DG{]} (2 December 2026).

Qiu, G. (2015). A family of higher-order isoperimetric inequalities.
\emph{Commun. Contemp. Math.} \textbf{17}(3), 1450015.

Schneider, R. (2014). \emph{Convex Bodies: The Brunn--Minkowski Theory}
(2nd expanded ed.). Encyclopedia of Mathematics and its Applications
\textbf{151}, Cambridge University Press.

Sheng, W., and Wang, Y. (2026). Alexandrov--Fenchel inequalities for
closed axisymmetric hypersurfaces. Preprint, arXiv:2610.15311
{[}math.DG{]} (11 October 2026).

Simons, J. (1968). Minimal varieties in Riemannian manifolds. \emph{Ann.
of Math.} (2) \textbf{88}(1), 62--105.

{[}MA{]} Thrussell, J. (2026a). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo,
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026b). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo, doi:10.5281/zenodo.23805266.

{[}M3{]} Thrussell, J. (2026). The quermassintegral ladder of convex
hypersurfaces in Euclidean four-space: exact Alexandrov--Fenchel
deficits, the depressed Steiner cubic, and Noether conservation laws.
Zenodo. doi:10.5281/zenodo.25017112.

{[}M6{]} Thrussell, J. (2026). Kubota's integral-geometric formulas on
hypersurfaces of Euclidean four-space: exact projection constants, the
signed non-convex extension, fold excesses, and intrinsic branch signs.
Zenodo. doi:10.5281/zenodo.25017118.

{[}M10{]} Thrussell, J. (2026). Degenerate and folded realizations in
Euclidean four-space: nonnegative scalar curvature and 2-convexity, the
chiral spinor Weitzenböck identity, 1-jet fold-seam recovery, and the
\(A_{2m-1}\) fold-birth hierarchy. Zenodo. doi:10.5281/zenodo.25017126.

\end{document}